\documentclass[11pt]{article}
\usepackage[a4paper,left=25mm,right=25mm,top=2cm,bottom=2cm]{geometry}
\usepackage{lmodern}
\usepackage{xcolor,microtype,mathtools,amssymb,amsthm}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!55!black,
  citecolor=blue!65!black,urlcolor=blue!65!black,
  bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=2,
  pdfpagemode=UseOutlines,
  bookmarksdepth=2,
  pdftitle={Weak type (1,1) bounds and Euclidean rigidity for centered maximal operators on lq sums},
  pdfauthor={Sheng-Chen Mao and Ye Zhang}
 ]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ind}{\mathbf{1}}

\newcommand{\TT}{\mathbb T}
\newcommand{\op}{\mathrm{op}}
\DeclareMathOperator{\tr}{tr}

\allowdisplaybreaks[2]
\title{\Large\bfseries Weak type $(1,1)$ bounds and Euclidean rigidity for\\ centered maximal operators on $\ell^q$ sums}
\author{Sheng-Chen Mao \and Ye Zhang}
\date{}

\begin{document}
\maketitle

\noindent\textbf{Abstract.}
We establish weak type $(1,1)$ bounds for the centered Hardy--Littlewood maximal operator on $\ell^q$ sums of $n$ real normed spaces of uniformly bounded dimension. For fixed $2<q<\infty$ the optimal constant lies between $cn^{1/6}/(\log n)^7$ and $C\sqrt n\log n$. For sums of copies of a single space and fixed $2\le q<\infty$, uniform boundedness holds if and only if $q=2$ and the space is Euclidean. We use matrices of multiplier correlations to control the overlap of averages of Riesz products at different radii. The upper bounds rely on a comparison of nearby centers and estimates for angular densities. In particular, for $q=2+n^{-\alpha}$ the threshold for polynomial growth is $\alpha=1/2$ whenever the summands have Banach--Mazur distance $1+O(n^{-\alpha})$ from Euclidean space. For $\ell^2$ sums of identical spaces, a perturbation of size $n^{-\alpha}$ has the same threshold if the first variation of the squared norm is nonquadratic.



\section{Introduction}
How stable is the dimension-free weak type $(1,1)$ estimate for Euclidean balls under a change of norm? In an $\ell^q$ sum, one can vary the exponent $q$, the norms of the summands, or both. Even for $q=2$ and two-dimensional summands, the weak type constant can grow polynomially while the Banach--Mazur distance of the entire sum from Euclidean space tends to one.

\subsection{Main results}
We measure the effect of the norm through the optimal weak type constant. On a finite-dimensional real normed space $X$ with Lebesgue measure, we take a ball $B$ of positive radius centered at the origin and denote by $C(X)$ the least constant in the inequality
\begin{equation}\label{weak}
 \lambda\,|\{x:\sup_{r>0}A_r|f|(x)>\lambda\}|\le C(X)\|f\|_1,\qquad
 A_r f(x):=\frac{1}{|rB|}\int_{x+rB} f(y)\,\dd y
\end{equation}
for $f\in L^1(X)$ and $\lambda>0$. We write $C_I(X)$ for the corresponding constant when the radii are restricted to $I\subset(0,\infty)$ and $C_{n,q}:=C(\ell_q^n)$. Since $A_r|f|(x)$ is continuous in $r>0$, the supremum is measurable. A change of variables shows that these constants are invariant under linear isometries and common dilations of the radii.

In dimension $n$, Stein and Str\"omberg~\cite[Theorems~1 and~3]{StSt83} proved an $O(n\log(2+n))$ bound for arbitrary norms and an $O(n)$ bound for Euclidean balls. Spector and Stockdale~\cite[Theorem~1.1]{SpSt26} improved the latter estimate to $O(\sqrt n\log(2+n))$. More recently, Wang, Yu, Zhang, Zhang, and Zhao~\cite[Theorem~B]{WYZZZ26} established the dimension-free estimate $\sup_n C_{n,2}<\infty$.

The behavior for cubes is different. Aldaz~\cite[Theorem, p.~1013]{Aldaz11} proved that $C_{n,\infty}\to\infty$. Aubrun~\cite[Theorem~1]{Aubrun09} obtained $C_{n,\infty}\gtrsim_\delta(\log n)^{1-\delta}$ for $0<\delta<1$. Iakovlev and Str\"omberg~\cite[Theorem, p.~908]{IS13} raised the lower bound to $cn^{1/4}$, and Peng, Tang, and Zheng~\cite[Theorem~1.1]{PTZ26} subsequently proved $C_{n,\infty}\ge c\sqrt n$.

For $1<p<\infty$, both families of balls admit dimension-free strong type bounds. M\"uller~\cite[Corollary~1, p.~310]{Muller90} obtained bounds independent of the dimension for $\ell^q$ balls with $1\le q<\infty$. Mirek, Niksi\'nski, Szarek, and Wr\'obel~\cite[Theorem~1.1]{MNSW26} proved bounds depending only on $p$ for unconditional convex bodies. Wang~\cite[Theorem~A]{Wang26} proved the corresponding estimate for all convex bodies with barycenter at the origin.

These strong type estimates leave open the dependence on the norm at the weak type endpoint. The lower bounds for cubes exploit a product structure that the balls of $\ell_q^n$ lack for finite $q$. Does $C_{n,q}$ grow at least polynomially for each $2<q<\infty$? If so, at what rate must $q$ approach two for polynomial growth to cease? A related question is whether the Euclidean estimate persists at $q=2$ when the coordinate lines are replaced by normed spaces.

To address all three questions, we consider real normed spaces $(E_j,\|\cdot\|_j)$ of dimensions $1\le m_j:=\dim E_j\le m$. We use the notation
\begin{equation}\label{space}
 X_q:=\Big(\bigoplus_{j=1}^n E_j\Big)_q,\qquad
 \|x\|_{X_q}:=\Big(\sum_{j=1}^n\|x_j\|_j^q\Big)^{1/q},\qquad D:=\sum_{j=1}^n m_j ,
\end{equation}
where $D$ is the dimension of $X_q$. The summands may vary with $n$. For the sums in \eqref{space} we assume $n\ge2$ and $2\le q\le Q<\infty$ unless otherwise specified. The implicit constants may depend on $m$ and $Q$. All lower bounds below hold with $C_{[1,2]}$ in place of $C$.

\begin{theorem}\label{main}
For $1\le q\le Q$ we have $C(X_q)\lesssim\sqrt n\log n$. For every $\delta>0$ the two bounds
\begin{equation}\label{full}
 \frac{n^{1/6}}{(\log n)^7}\lesssim_\delta C(X_q)\lesssim \sqrt n\log n
\end{equation}
hold uniformly for $2+\delta\le q\le Q$.
\end{theorem}

For one-dimensional summands, \eqref{full} answers the first question affirmatively. We impose no smoothness assumption on the norms. The bound on their dimensions is essential for an upper estimate in terms of $n$. For example, if $E_j=\ell_q^{n^4}$ for a fixed $q>2$, then $X_q=\ell_q^{n^5}$. By the scalar case of \eqref{full}, the ratio $C(X_q)/(\sqrt n\log n)$ tends to infinity.

The dependence on $\delta$ in \eqref{full} matters as $q$ decreases to two. To measure the departure from Euclidean geometry, we write
\begin{equation}\label{dev}
 d(E):=\inf_T\|T\|\|T^{-1}\|,\qquad \delta_j:=(q-2)+(d(E_j)-1),
\end{equation}
where $T$ ranges over the isomorphisms from $E$ onto $\ell_2^{\dim E}$. Thus $d(E)$ is the Banach--Mazur distance to Euclidean space. We denote the sum of $n$ copies of $E$ by $\ell_q^n(E)$. In the following upper bound, $p$ is a free moment parameter. In the lower bound we count the indices for which $\delta_j$ is at least a prescribed threshold.

\begin{theorem}\label{geom}
For $2\le q\le Q$ and every $p\ge2$ we have
\begin{equation}\label{stabU}
 C(X_q)\lesssim \exp\!\left(C\left(\frac{\log n}{p}
       +\sum_{j=1}^n\min\{\delta_j,p\delta_j^2\}\right)\right).
\end{equation}
If $\delta>0$ and $k:=\#\{j:\delta_j\ge\delta\}\ge2$, then
\begin{equation}\label{many}
 C(X_q)\gtrsim_\delta k^{1/6}/(\log k)^7 .
\end{equation}
In particular, for a fixed nonzero finite-dimensional space $E$ and fixed $2\le q<\infty$,
\begin{equation*}
 \sup_n C(\ell_q^n(E))<\infty
 \quad\Longleftrightarrow\quad q=2\ \text{and $E$ is Euclidean}.
\end{equation*}
\end{theorem}

The equivalence in Theorem~\ref{geom} expresses Euclidean rigidity for repeated summands. At $q=2$ there is also a classification for summands drawn from a finite list. The constants are uniformly bounded if and only if the number of non-Euclidean summands is uniformly bounded. Sufficiency follows by letting $p\to\infty$ in \eqref{stabU}. For necessity we use \eqref{many} with the smallest positive value of $d(E_j)-1$ on the list, if there is one.

When $\max_j\delta_j\to0$, no fixed $\delta>0$ meets the hypothesis of \eqref{many} for large $n$. The quadratic term in \eqref{stabU} suggests the scale $n^{-1/2}$ for perturbations of comparable size. We show that this scale is critical for polynomial growth.

\begin{theorem}\label{trans}
For $\alpha>0$ we set $\eta:=n^{-\alpha}$ and $q_n:=2+\eta$. Suppose that $d(E_j)\le1+A\eta$ for all $j$, where $A\ge0$ is independent of $n$. Then
\begin{equation}\label{crit}
 \begin{cases}
 C(X_{q_n})\gtrsim n^{(1-2\alpha)/6}/(\log n)^{7+(m-1)/6}&\text{if }0<\alpha<1/2,\\
 C(X_{q_n})\le\exp(C\sqrt{\log n})&\text{if }\alpha=1/2,\\
 \sup_n C(X_{q_n})<\infty&\text{if }\alpha>1/2 .
 \end{cases}
\end{equation}
The constants may also depend on $A$ and $\alpha$.

The same bounds hold for $C(\ell_{2+\epsilon}^n(E_s))$ if $s,\epsilon\ge0$, $s+\epsilon=\eta$, and the norms of the spaces $E_s$ on $\R^m$ satisfy
\begin{equation}\label{var}
 \|y\|_{E_s}^2=1+sP(y)+o(s)\quad(s\downarrow0),\qquad |y|_2=1,\qquad E_0=\ell_2^m ,
\end{equation}
uniformly on the sphere, where $P$ is not the restriction of a quadratic form. In this case the constants may depend on the family $(E_s)$ and on $\alpha$.
\end{theorem}

The restriction on $P$ in \eqref{var} is necessary for a conclusion based only on the first variation. For a symmetric matrix $S$, the norms $|(I+sS/2)y|_2$ are Euclidean for small $s$, and the first variation of their squares is $P(y)=y^{\mathsf T}Sy$. With $\epsilon=0$ the resulting sums are Euclidean.

To see how a nonquadratic variation affects the endpoint, we consider the two-dimensional norms $\|y\|_{E_s}^2:=|y|_2^2+s\|y\|_4^2$. The triangle inequality follows from that of $\ell^2$. The function $\|y\|_4^2$ fails the parallelogram identity at the two coordinate vectors, so the hypothesis on $P$ in \eqref{var} holds. For $s=n^{-\alpha}$, $0<\alpha<1/2$, and $X:=\ell_2^n(E_s)$ we obtain
\begin{equation*}
 d(X)\le \sqrt{1+n^{-\alpha}}\longrightarrow 1,\qquad
C(X)\gtrsim_\alpha\frac{n^{(1-2\alpha)/6}}{(\log n)^{7+1/6}} .
\end{equation*}
Thus even convergence to Euclidean space in Banach--Mazur distance does not preclude polynomial growth of the weak type constant.

The threshold in \eqref{crit} concerns polynomial growth. The estimate at $\alpha=1/2$ is subpolynomial, and it remains open whether the constants are uniformly bounded there. For fixed $2<q<\infty$, the precise order of growth in \eqref{full} is also unknown. We explain below where the difference between the two powers of $n$ arises.

\subsection{Method and comparison}
For cubes, Peng, Tang, and Zheng~\cite[Theorem~1.1]{PTZ26} use finite product grids to compare counts at several radii. Their argument exploits the factorization of cube averages. For Euclidean balls, Wang et al.~\cite[proof of Lemma~5.16, (5.86)--(5.87)]{WYZZZ26} order the radii so that increments of an auxiliary maximum can be summed along a ray. Two difficulties arise for the sums in \eqref{space}. The ball constraint couples all the coordinates, and a radial displacement may be too large in an individual summand for uniform control of the error at the boundary.

The common starting point for our estimates is a comparison between normalized volume on a suitable ball and the product of the densities proportional to $\exp(-\|y\|_j^q)$. The measures induce the same distribution of directions. Moreover, on summands of total dimension at most $D/2$, the ball marginal is bounded by twice the product marginal. Although this comparison is one-sided, we can also use it for the lower bound. We construct functions depending on these summands whose product averages have small pairwise overlap at different radii. The same is then true of their ball averages, and each average still has integral one over the phases.

For the upper bound in \eqref{full}, we use the localization of Naor and Tao~\cite[Theorem~1.1]{NT10} to restrict the radii to $[1,D]$. We then modify the comparison along rays by bounding the speed separately in each summand. Two centered sums control the change in volume and the displacement of the boundary. An estimate for symmetric second differences permits displacements of size $D^{-1/2}$ even for nonsmooth norms. Covering the interval of radii on the logarithmic scale now requires only $O(\sqrt D\log D)$ subintervals. Near Euclidean space we obtain \eqref{stabU} by comparing angular densities. The linear term in the estimate of each small perturbation is nonpositive because each density has integral one.

For the lower bound, we must distinguish many dilations of the same function. We form Riesz products indexed by the edges of a graph and average over independent signs at the vertices. Only edge sets of even degree at every vertex contribute. For related uses of cycles and signed cycles, see Mossel, Neeman, and Sly~\cite[preprint, \S3]{MNS15} and Banerjee~\cite[preprint, Definition~4.1]{Banerjee18}. In our construction each pair of summands labels at most one edge. Averaging over the assignments of labels relates a cycle of length $k$ to the trace of the $k$th power of a matrix of multiplier correlations. We choose the matrices so that their norms are close to one at equal radii and decrease at least quadratically with separation in the dilation parameter. A bounded inverse on a space of holomorphic functions allows the multipliers to vary from one summand to the next, even near a multiple zero.

Suppose a positive proportion of the summands admit multipliers of size at least $\rho$. Up to logarithmic factors, our count of intersecting cycles permits lengths of order $(n\rho^2)^{1/3}$, and the quadratic decay distinguishes $(n\rho^2)^{1/6}$ radii. For $q$ bounded away from two, we can take $\rho$ independent of $n$. As $q$ tends to two, we choose a direction and a frequency in each summand at which the Gaussian and its perturbation have comparable size. Under the hypotheses of Theorem~\ref{trans}, a common dilation then produces the same limiting profile in every summand, with $\rho$ of order $n^{-\alpha}$ up to logarithmic factors. Thus $n\rho^2$ grows polynomially precisely when $\alpha<1/2$.

\subsection{Notation and outline}
We collect the conventions used throughout the proofs. We write $a\lesssim b$ if $a\le Cb$ and $a\sim b$ if $a\lesssim b$ and $b\lesssim a$. Subscripts indicate additional dependence of the constants. The Euclidean norm is denoted by $|\cdot|_2$, the corresponding operator norm by $\|\cdot\|_{\op}$, and the trace by $\tr$. Haar measure on each torus and surface measure $\sigma$ on each sphere have total mass one. All logarithms are natural.

The article is organized as follows. In Section~\ref{upper} we prove the upper bounds. In Section~\ref{graph} we derive a criterion for lower bounds in terms of finite matrices. In Section~\ref{mat} we construct these matrices and prove the lower bounds in Theorems~\ref{main} and~\ref{geom}. In Section~\ref{limit} we complete the proof of Theorem~\ref{trans}.

\section{Upper bounds by comparison of averages}\label{upper}
We prove the upper estimates in \eqref{full}, \eqref{stabU} and \eqref{crit}. For the first we compare averages at nearby centers and radii. The other two estimates follow from a comparison of angular densities. Both arguments use localization in the radius and a product measure associated with $X:=X_q$. We allow $1\le q\le Q$ until Section~\ref{ang}.

The volume ratio at radii $r$ and $(1+1/D)r$ is $(1+1/D)^D\le e$. By the localization theorem of Naor and Tao~\cite[Theorem~1.1]{NT10} with microdoubling constant $5$ and by dilation invariance, we have
\begin{equation}\label{local}
C(X)\lesssim 1+C_{[1,D]}(X).
\end{equation}
We next choose the radius of $B$ so that low-dimensional marginals admit a simple comparison with a product measure. In terms of the block norms we set
\begin{equation}\label{dens}
 \phi_j(y):=\|y\|_j^q,\quad \Phi(x):=\sum_j\phi_j(x_j),\quad B:=\{x:\Phi(x)\le D/q\},
 \quad g_j(y):=c_j^{-1}e^{-\phi_j(y)},
\end{equation}
where $c_j:=\int_{E_j}e^{-\phi_j}=|\{\phi_j\le1\}|\Gamma(1+m_j/q)$. The formula for $c_j$ follows by integrating $e^{-v}=\int_v^\infty e^{-s}\,\dd s$ at $v=\phi_j(y)$ and using homogeneity. The same calculation yields $|\{\Phi\le u\}|=u^{D/q}\prod_j c_j/\Gamma(1+D/q)$ for $u>0$.

For any nonnegative $F$ depending only on summands of total dimension $d<D$ we have
\begin{equation}\label{slice}
 A_r F(x)\le\frac{D}{D-d}\,T_rF(x),\qquad
 T_rF(x):=\int_X F(x-ry)\prod_j g_j(y_j)\,\dd y .
\end{equation}
It suffices to compare the marginals at $x=0$, $r=1$. We write $a:=d/q$, $b:=D/q$ and denote by $s$ the sum of the $\phi_j(y_j)$ over the selected summands. Applying the volume formula to the complementary summands, we obtain the following ratio of the ball marginal to the product marginal
\begin{equation*}
 \frac{\Gamma(b+1)}{b^a\Gamma(b-a+1)} e^s(1-s/b)_+^{b-a}.
\end{equation*}
The logarithmic derivative with respect to $s$ is $(a-s)/(b-s)$ for $0<s<b$. Thus the maximum occurs at $s=a$ and equals $G(b)/G(b-a)$ for $G(x):=\Gamma(1+x)e^x x^{-x}$. Convexity of $\log\Gamma$ by H\"older's inequality and the recurrence for $\Gamma$ imply
\begin{equation*}
 (\log G)'(x)=(\log\Gamma)'(1+x)-\log x
 \le\log(1+x)-\log x\le1/x\qquad(x>0).
\end{equation*}
Integration on $[b-a,b]$ proves \eqref{slice}.

\subsection{Second differences and a change of variables}\label{diff}
To compare centers, we approximate the convex function $\Phi$ in \eqref{dens} by a supporting affine function. A pointwise quadratic error bound can fail even in dimension two. We shall bound the sum of the second differences on most of $B$ and construct a change of variables for which this bound applies at all relevant radii.

For $1\le r\le D$ and $j:=\lceil D\log r\rceil$, nesting implies $A_r|f|\le e A_{e^{j/D}}|f|$. There are only $O(D\log D)$ such indices, so \eqref{local} suffices for bounded $D$. We may therefore assume that $D$ is sufficiently large in terms of $m,Q$.

We write $V:=|B|$, $h:=D^{-1/2}$ and $\|z\|_\infty:=\max_j\|z_j\|_j$. Integration against $g_j$ in \eqref{dens} is denoted by $\mathbb E_j$. For functions $b_j$ of a single block with $\mathbb E_j b_j=0$, we deduce from \eqref{slice} that
\begin{equation}\label{block}
 \frac1V\int_B\left|\sum_j b_j(z_j)\right|^2\,\dd z
 \lesssim \sum_j\mathbb E_j|b_j|^2.
\end{equation}
Indeed, we group consecutive blocks until their total dimension first reaches $D/2$. For $D\ge4m$ this group and its complement each have dimension at most $3D/4$. We apply \eqref{slice} to the square of each partial sum. The mixed terms integrate to zero under the product measure, which proves \eqref{block}.

For the symmetric difference $\Delta_a^2\phi(z):=\phi(z+a)+\phi(z-a)-2\phi(z)$ we introduce
\begin{equation}\label{rem}
 R_{j,h}(z):=\max_{\|a\|_j\le h}\Delta_a^2\phi_j(z),\qquad
 R_h(z):=\sum_j R_{j,h}(z_j)\ge\Delta_d^2\Phi(z)\quad(\|d\|_\infty\le h).
\end{equation}
We claim that $\mathbb E_jR_{j,h}\lesssim h^2$ and $\mathbb E_jR_{j,h}^2\lesssim h^3$. In the proof of these estimates we suppress the block index on $\phi_j$ and denote the unit ball of $E_j$ by $U$. As a function of $a$, the second difference is nonnegative and convex. For $a\in hU$ its value is bounded by its average on $a+hU$, hence by $2^{m_j}$ times its average on $2hU$. For $w:=e^{-\phi/2}$ and $a\in2hU$, a translation in one of the integrals yields
\begin{equation*}
 \int \Delta_a^2\phi(z)w(z)\,\dd z=
 \int(\phi(z+a)-\phi(z))(w(z)-w(z+a))\,\dd z\lesssim c_jh^2 .
\end{equation*}
To justify the inequality, we use $|\phi(z+a)-\phi(z)|\lesssim h(1+\|z\|_j)^{q-1}$ and
$|w(z)-w(z+a)|\le|\phi(z+a)-\phi(z)|(w(z)+w(z+a))/2$, followed by radial integration. Averaging over $a\in2hU$ now yields $\int R_{j,h}w\lesssim c_jh^2$. The estimates for the first two moments follow from $R_{j,h}w\lesssim h$ and $g_j=w^2/c_j$. In particular, $\sum_j\mathbb E_jR_{j,h}\lesssim nh^2\le1$. For $C_0$ sufficiently large, Chebyshev's inequality and \eqref{block} applied to $R_{j,h}-\mathbb E_jR_{j,h}$ imply
\begin{equation}\label{bad}
 |\{z\in B:R_h(z)>C_0/2\}|\lesssim Vnh^3\le Vh .
\end{equation}

A displacement of order $h$ in each block is therefore admissible outside a set of relative volume $O(h)$. To realize such displacements we replace ordinary dilation by a map of bounded speed in every block. For $r:=\|w_j\|_j$, we choose $a_j$ so that $a_j\mathbb E_j[r^q/(1+r)]=\mathbb E_j r^q=m_j/q$. By radial integration, $a_j\sim1$ uniformly in $j$. Our map is
\begin{equation}\label{map}
 \psi_j(w_j):=\frac{a_j w_j}{1+\|w_j\|_j},\qquad
 \psi(w):=(\psi_j(w_j))_j,\qquad Y_t(w):=w+t\psi(w).
\end{equation}
For $0\le t\le h$ the map $Y_t$ is bijective by radial monotonicity in each block. In polar coordinates the Jacobian is
\begin{equation}\label{jac}
 J_t(w):=\prod_j\left(1+\frac{ta_j}{1+u_j}\right)^{m_j-1}
         \left(1+\frac{ta_j}{(1+u_j)^2}\right),\qquad u_j:=\|w_j\|_j .
\end{equation}
For every $b>0$ we shall prove that
\begin{equation}\label{flow}
 \int\sup_{0\le t\le h}e^{-Dt}J_t(w)
 \ind_{\{\Phi(e^{-t}Y_t(w))\le D/q+b\}}\,\dd w\lesssim_b V .
\end{equation}
The supremum is measurable by upper semicontinuity in $(t,w)$ and compactness of the time interval.

To prove \eqref{flow}, we write $z:=e^{-t}Y_t(w)$ and majorize the indicator by $\chi(\Phi(z)-D/q)$, where $0\le\chi\le1$ is smooth, one on $(-\infty,b]$ and zero on $[b+1,\infty)$. To differentiate $\mathcal J_t:=e^{-Dt}J_t(w)\chi(\Phi(z)-D/q)$, we use two functions of the block radius,
\begin{equation*}
 b_j(r):=a_j\left(\frac{m_j}{1+r}-\frac r{(1+r)^2}\right)-m_j,\qquad
 d_j(r):=q r^q\left(\frac{a_j}{1+r}-1\right).
\end{equation*}
Both functions have uniformly bounded second moments and mean zero under $g_j$. For $d_j$ the latter assertion follows from the choice of $a_j$. For $b_j$, integration of the derivative of $a_jr^{m_j}e^{-r^q}/(1+r)$ over $(0,\infty)$ yields $\mathbb E_j b_j=q a_j\mathbb E_j[r^q/(1+r)]-m_j=0$.

For $r_j:=\|z_j\|_j=e^{-t}u_j(1+ta_j/(1+u_j))$, differentiation of \eqref{map} and \eqref{jac} yields
\begin{align*}
 \partial_t\log(e^{-Dt}J_t)
 &=\sum_j\left(\frac{(m_j-1)a_j}{1+u_j+ta_j}
 +\frac{a_j}{(1+u_j)^2+ta_j}-m_j\right),\\
 \partial_t r_j&=r_j\left(\frac{a_j}{1+u_j+ta_j}-1\right).
\end{align*}
Since $|r_j-u_j|\lesssim tu_j$ and $r_j\sim u_j$, replacing $u_j$ by $r_j$ and deleting $ta_j$ in each denominator changes each fraction by $O(t)$. Consequently,
\begin{equation*}
 \partial_t\log(e^{-Dt}J_t)=\sum_j b_j(r_j)+O(Dt),\qquad
 \partial_t\Phi(z)=\sum_j d_j(r_j)+O(t\Phi(z)).
\end{equation*}
In the integral of $|\partial_t\mathcal J_t|$, the factor $e^{-Dt}J_t$ is precisely the Jacobian of $w\mapsto z$. Since $\chi$ and $\chi'$ vanish for $\Phi(z)>D/q+b+1$, we obtain
\begin{equation*}
 \int|\partial_t \mathcal J_t|\,\dd w\lesssim_b
 \int_{\Phi(z)\le D/q+b+1}
 \left(\left|\sum_j b_j(r_j)\right|+\left|\sum_j d_j(r_j)\right|+Dt\right)\dd z
 \lesssim_b V\sqrt D .
\end{equation*}
For the last inequality we dilate $B$ by $(1+q(b+1)/D)^{1/q}=1+O_b(D^{-1})$. The volume increases by a bounded factor. The change in either sum is $O_b(1)$ because $r(|b_j'(r)|+|d_j'(r)|)\lesssim 1+r^q$ and $\sum_j(1+r_j^q)\lesssim_b D$ on the enlarged ball. The estimate now follows from \eqref{block} and Cauchy--Schwarz on $B$, since $Dt\le\sqrt D$. Finally, $\int \mathcal J_0\lesssim_b V$ and $\sup_{0\le t\le h}\mathcal J_t\le \mathcal J_0+\int_0^h|\partial_t\mathcal J_t|\,\dd t$. As $h\sqrt D=1$, this proves \eqref{flow}.

\subsection{Comparison of nearby radii}\label{radii}
We now prove the upper bound in Theorem~\ref{main}. The aim is to bound the weak type constant on an interval of logarithmic length comparable to $h=D^{-1/2}$. The second differences in \eqref{rem} and the change of variables in Section~\ref{diff} allow us to compare different centers. We use \eqref{flow} to integrate the increments associated with different centers.

We choose $T:=\kappa_0 h$ with $0<\kappa_0\le1$ so small that $\kappa_0\|\psi(w)\|_\infty\le1/2$ for all $w$. For $\mathcal A_t:=A_{e^t}$ and $K_T:=C_{[1,e^T]}(X)$, a covering of $[0,\log D]$ by intervals of length $T$ and \eqref{local} imply
\begin{equation*}
 C(X)\lesssim 1+(1+T^{-1}\log D)K_T.
\end{equation*}
It suffices to show $K_T\lesssim1$. Since $\sup_{0\le t\le T}\mathcal A_t|f|\le e^{DT}\mathcal A_T|f|$ by nesting, $K_T\le e^{DT}<\infty$ and we may assume $DT\ge1$.

For $0\le f\in L^1(X)$ we estimate the level set at height two. The part of $\mathcal A_t f(x)$ with $R_h(e^{-t}(x-v))\ge C_0$ has a common majorant $U_f$ satisfying $\|U_f\|_1\lesssim\|f\|_1$ for $0\le t\le T$. Indeed, if $s:=\lceil Dt\rceil/D$ and $a:=e^{t-s}$, then the larger ball at time $s$ contains the original ball and $e^{D(s-t)}\le e$. By homogeneity and \eqref{rem},
\begin{equation*}
 R_h(az)=a^qR_{h/a}(z)\ge e^{-q/D}R_h(z)>\tfrac12 R_h(z)
 \qquad\text{when }R_h(z)>0
\end{equation*}
for large $D$. We may therefore take $U_f$ to be $e$ times the sum of the averages at the rounded times $s$ restricted to $R_h(e^{-s}(x-v))>C_0/2$. By \eqref{bad} each has $L^1$ norm at most $Ch\|f\|_1$, and there are $O(h^{-1})$ such times.

We localize the level set further by taking $H:=16$ and $\Omega:=\{x:\mathcal A_t f(x)\le H e^{D(-t)_+/2}\text{ for all }t\le T\}$. On each interval $[-(j+1)T,-jT]$ with $j\ge0$, the threshold is at least $H e^{j/2}$ since $DT\ge1$. Applying the bound $K_T$ on these intervals and on $[0,T]$, we obtain
\begin{equation}\label{exc}
 |\Omega^c|\le H^{-1}\left(1+\sum_{j\ge0}e^{-j/2}\right)K_T\|f\|_1\le K_T\|f\|_1/4 .
\end{equation}
We will estimate the measure of the remaining set
\begin{equation*}
 \mathcal E:=\Omega\cap\{U_f\le1\}\cap\{\sup_{0\le t\le T}\mathcal A_t f>2\}.
\end{equation*}
For each $x_0\in\mathcal E$ there is a $t\in[0,T]$ with $\mathcal A_t f(x_0)>2$. Writing $u_v:=e^{-t}(x_0-v)$, we denote by $\langle\cdot\rangle$ the average with respect to $f(v)\,\dd v$ on $\{v:u_v\in B,\ R_h(u_v)<C_0\}$. This set has $f$-mass greater than $e^{Dt}V$ because $U_f(x_0)\le1$. For $x\in\Omega$ write $d:=e^{-t}(x-x_0)$ and $s_x(v):=D/q-\Phi(u_v+d)$. If $s_x(v)\ge a\ge0$, then
\begin{equation*}
 \Phi(e^{-t}(x-v))\le(D/q)(1-qa/D)\le(D/q)e^{-qa/D},
\end{equation*}
so $x-v\in e^{t-a/D}B$. Integrating the level sets of $(s_x)_+$ and using the lower bound on the mass, we obtain
\begin{equation}\label{pos}
 \langle(s_x)_+\rangle\le\int_0^{D/q}e^{-a}\mathcal A_{t-a/D}f(x)\,\dd a
 \le H\int_0^\infty e^{-a/2}\,\dd a=2H .
\end{equation}
The last step uses $D(a/D-t)_+\le a$ in the definition of $\Omega$.

The convex function $\mathcal G(d):=\langle\Phi(u_v+d)\rangle$ has a supporting functional $\Lambda$ at zero by the Hahn--Banach theorem applied to its one-sided directional derivative. For $\|d\|_\infty\le h$ we have by \eqref{rem}
\begin{equation}\label{supp}
 0\le \mathcal G(d)-\mathcal G(0)-\Lambda[d]\le \mathcal G(d)+\mathcal G(-d)-2\mathcal G(0)\le C_0 .
\end{equation}
Also, for all $d$,
\begin{equation}\label{der}
 |\Lambda[d]|\lesssim D\|d\|_\infty .
\end{equation}
Indeed, for $z\in B$ and $\|d\|_\infty\le1$ the absolute increment of $\Phi$ is at most $C\|d\|_\infty\sum_j(1+\|z_j\|_j)^{q-1}\lesssim D\|d\|_\infty$. The estimate for $\Lambda$ follows by averaging this bound in both directions and using linearity.

With $P_*:=2+C_0+2H$ we define
\begin{equation}\label{cap}
 \mathcal H(x):=2-\Lambda[d]-2P_*\|d\|_\infty/h\quad(\|d\|_\infty\le h)
\end{equation}
and $\mathcal H(x):=0$ outside the box. Inside it, the remainder estimate \eqref{supp} and $\mathcal G(0)\le D/q$ imply $-\Lambda[d]\le D/q-\mathcal G(d)+C_0=\langle s_x\rangle+C_0$. Thus \eqref{pos} yields $\mathcal H(x)\le P_*-2P_*\|d\|_\infty/h$ for $x\in\Omega$ in the box. On the other hand, $\mathcal H(x)>0$ implies $-\Lambda[d]>-2$ and hence $\langle s_x\rangle\ge-2-C_0$. On $\Omega\cap\{\mathcal H>0\}$ we conclude that
\begin{equation}\label{box}
 \mathcal H\le P_*,\qquad \|d\|_\infty<h/2,\qquad
 \langle(s_x)_-\rangle=\langle(s_x)_+\rangle-\langle s_x\rangle\le P_* .
\end{equation}
For the pair $(t,x_0)$ we choose a sign $\varepsilon$ such that $\varepsilon\Lambda[\psi(u_y)]\ge0$ on at least half the mass defining $\langle\cdot\rangle$. This choice is independent of $x$. Intersecting that subset with $\{y:s_x(y)\ge-4P_*\}$ produces a set $S_x$. By the bound for $\langle(s_x)_-\rangle$ in \eqref{box}, at most a quarter of the original mass is lost. Hence $\int_{S_x}f\ge e^{Dt}V/4$ whenever $x\in\Omega$ and $\mathcal H(x)>0$.

We order finitely many pairs $(t_i,x_{0,i})$ of the same sign by decreasing $t_i$ for $\varepsilon=1$ and increasing $t_i$ for $\varepsilon=-1$. For the functions $\mathcal H_i$ in \eqref{cap} we write $M_0:=0$, $M_i:=\max(M_{i-1},\mathcal H_i)$ and $\Delta_i:=M_i-M_{i-1}$. We use $S_{i,x}$ from the $i$th pair when $x\in\Omega$ and $\Delta_i(x)>0$, and the empty set otherwise. Since $\Delta_i(x)>0$ implies $\mathcal H_i(x)>0$, on $\Omega$ we have
\begin{equation*}
 \Delta_i(x)\le\frac{4e^{-Dt_i}}{V}\Delta_i(x)\int_{S_{i,x}}f(y)\,\dd y .
\end{equation*}
After summation and integration, we apply Tonelli's theorem and substitute $x=x_i:=y+Y_{t_i}(w)$ in the $i$th integral, with $Y_{t_i}$ and $J_{t_i}$ as in \eqref{map} and \eqref{jac}. This yields
\begin{equation}\label{sum}
 \int_\Omega M_{\rm last}\,\dd x\le\frac4V\int f(y)\int
 \sum_i e^{-Dt_i}J_{t_i}(w)\ind_{S_{i,x_i}}(y)\Delta_i(x_i)\,\dd w\,\dd y.
\end{equation}
For each contributing index, $s_{x_i}(y)\ge-4P_*$, so the weight is bounded by the supremum in \eqref{flow} with $b=4P_*$.

For each $y,w$ we compare consecutive contributing indices $i<j$. In the notation of pair $i$, moving from $x_i$ to $x_j$ replaces $d$ by $d+\lambda\psi(w)$ with $\lambda:=e^{-t_i}(t_j-t_i)$. Both points lie in the box in \eqref{cap}, since by \eqref{box} $\|d\|_\infty<h/2$ and $T\|\psi(w)\|_\infty\le h/2$. By $u_y+d=e^{-t_i}Y_{t_i}(w)$,
\begin{equation*}
\|u_y-e^{-t_i}w\|_\infty\le\|d\|_\infty+t_i\|\psi(w)\|_\infty\le h,\qquad
 \|\psi(w)-\psi(u_y)\|_\infty\lesssim h .
\end{equation*}
The second estimate follows from the uniform Lipschitz bound for $\psi_j$ in \eqref{map} and the inequality $\|\psi_j(aw_j)-\psi_j(w_j)\|_j\lesssim |a-1|$ for $1/2\le a\le2$. The ordering ensures that $\lambda\Lambda[\psi(u_y)]\le0$. Thus $-\lambda\Lambda[\psi(w)]\ge-CDh|\lambda|$ by \eqref{der}. The last term of \eqref{cap} is $2P_*/h$-Lipschitz in $d$. Since $M_{j-1}(x_j)\ge \mathcal H_i(x_j)$, we conclude that
\begin{equation}\label{tel}
\Delta_j(x_j)\le \mathcal H_j(x_j)-\mathcal H_i(x_j)
 \le \mathcal H_j(x_j)-\mathcal H_i(x_i)+C(Dh+h^{-1})|t_j-t_i| .
\end{equation}
We sum \eqref{tel} over consecutive contributing indices. The differences telescope, the first increment is bounded by the initial value of $\mathcal H_i$, and the time gaps sum to at most $T$. By \eqref{box}, the total is at most $P_*+C(Dh+h^{-1})T\lesssim1$. Consequently, \eqref{flow} bounds the inner integral in \eqref{sum} by $CV$, and $\int_\Omega M_{\rm last}\lesssim\|f\|_1$.

Each $x_0\in \mathcal E$ has a neighborhood on which its function $\mathcal H$ exceeds one. Every compact subset of $\mathcal E$ is covered by finitely many of these neighborhoods. Applying the integral bound to each sign separately and using inner regularity, we obtain $|\mathcal E|\lesssim\|f\|_1$. The bound for $U_f$ and \eqref{exc} now imply that the full level set at height two has measure at most $(C+K_T/4)\|f\|_1$. By homogeneity, $K_T\le2C+K_T/2$. This proves the upper bound in Theorem~\ref{main}.

\subsection{Stability under changes of the angular density}\label{ang}
For $2\le q\le Q$ we can improve the estimate of Section~\ref{radii} when the deviations $\delta_j$ in \eqref{dev} are small. We shall compare the radial extent of $B$ with that of a Euclidean ball of the same volume. The moment estimate below controls the exceptional directions in this comparison.

We choose coordinates so that $|y|_2\le\|y\|_j\le d(E_j)|y|_2$ in each summand. The distances are attained and bounded by $m$, as we verify in Section~\ref{scal}. For $g_j$ as in \eqref{dens}, we write $g_{0,j}(y):=\pi^{-m_j/2}e^{-|y|_2^2}$ and $\mathcal L_j:=\log(g_j/g_{0,j})$. Uniformly in $j$,
\begin{equation*}
 \mathcal L_j\lesssim\delta_j,\qquad |\mathcal L_j(y)|\lesssim\delta_j(1+|y|_2^{Q+1}),\qquad \int \mathcal L_jg_{0,j}\le0 .
\end{equation*}
Indeed, the logarithm of the ratio of normalizing constants is $O(\delta_j)$ by \eqref{dens} and volume comparison. For $r:=|y|_2$ we have $0\le\|y\|_j^q-r^q\lesssim(d(E_j)-1)r^q$ and $r^2-r^q\lesssim q-2$, with $|r^2-r^q|\lesssim(q-2)(1+r^{Q+1})$ by differentiation in $q$. The last bound follows from Jensen's inequality since $\int e^{\mathcal L_j}g_{0,j}=1$.

For $p\ge2$ these estimates yield
\begin{equation}\label{mgf}
 \log\int e^{p\mathcal L_j}g_{0,j}\lesssim p\min\{\delta_j,p\delta_j^2\}.
\end{equation}
The linear bound follows from the upper bound for $\mathcal L_j$. When $p\delta_j\le1$, we use $e^{p\mathcal L_j}\le1+p\mathcal L_j+Cp^2 \mathcal L_j^2$ and integrate to get the quadratic bound.

For the Euclidean unit ball $B_2^D$ we put $v:=(|B|/|B_2^D|)^{1/D}$. Normalized volume on $B$ and the product density $\prod_jg_j$ induce the same density $F_B$ with respect to $\sigma$ on the Euclidean unit sphere. Indeed, both radial integrals are proportional to $\|\theta\|_X^{-D}$. Consequently the radial extent of $B$ is $v F_B(\theta)^{1/D}$. Integrating the ratio of the product density to the Gaussian along each ray, we find
\begin{equation*}
 F_B(\theta)=\frac{2}{\Gamma(D/2)}\int_0^\infty
 \exp\!\left(\sum_j \mathcal L_j(r\theta_j)\right)e^{-r^2}r^{D-1}\,\dd r .
\end{equation*}
Jensen's inequality for this radial probability measure, followed by integration in $\theta$ and the moment bound \eqref{mgf}, yields
\begin{equation}\label{angp}
 \int F_B^p\,\dd\sigma\le\prod_j\int e^{p\mathcal L_j}g_{0,j}
 \le\exp(CpS),\qquad S:=\sum_j\min\{\delta_j,p\delta_j^2\}.
\end{equation}
We choose $a:=C_0((\log n)/p+S)$ with $C_0$ sufficiently large. By \eqref{angp}, the portion $U$ of $B$ in directions with $F_B>e^a$ satisfies
\begin{equation*}
 |U|/|B|=\int_{\{F_B>e^a\}}F_B\,\dd\sigma\le e^{-(p-1)a+CpS}\le n^{-4}.
\end{equation*}
The rest of $B$ lies in $v e^{a/D} B_2^D$, of volume $e^a|B|$. Its contribution is bounded by $e^a$ times the Euclidean maximal function. For $1\le r\le D$ the sets $rU$ are nested, so rounding $r$ up to the next $e^{j/D}$ changes the volume by a factor of at most $e$. The sum of the $L^1$ norms of the exceptional kernels at these radii is $O(D\log D\, n^{-4})$. By \eqref{local} and the Euclidean estimate of Wang et al.~\cite[Theorem~B]{WYZZZ26}, we obtain $C(X)\lesssim 1+e^a$, proving \eqref{stabU}.

In both cases of Theorem~\ref{trans}, norm comparison in \eqref{dev} yields $\delta_j\lesssim n^{-\alpha}$. Indeed, under \eqref{var} the squared norm on the unit sphere is $1+O(s)$ with $s\le n^{-\alpha}$. For $\alpha\ge1/2$ we take $p:=n^{\alpha-1/2}\sqrt{\log n}$, which exceeds two for large $n$. Then
\begin{equation*}
 \frac{\log n}{p}+S\le\frac{\log n}{p}+p\sum_j\delta_j^2
 \lesssim n^{1/2-\alpha}\sqrt{\log n}.
\end{equation*}
This proves the upper bounds in \eqref{crit}. For bounded $n$ the upper estimate in Theorem~\ref{main} suffices.

\section{From finite matrices to ball averages}\label{graph}
We turn to the lower bounds for $2\le q\le Q$. In this section we reduce them to two spectral estimates for a family of matrices. The entries are averages over pairs of summands. To pass from these matrices to a single function on $X$, we assign distinct pairs to the edges of a graph and compare the resulting Riesz products at several radii.

\subsection{Product averages and the matrix criterion}
The multipliers of the product averages $T_r$ in \eqref{slice} factor over disjoint pairs of summands. We first specify how their correlations enter the matrices. For $\xi\in E_j^*$ we write $\widehat g_j(\xi):=\int_{E_j}e^{-i\xi(y)}g_j(y)\,\dd y$. These transforms are real on real frequencies and entire on every complex line since $q\ge2$. For a pair $p=(i,j)$ we write $x_p:=(x_i,x_j)$. Given parameters $0<\tau,\rho\le1$, we consider real functions $v_p$ of the form
\begin{equation}\label{freq}
 \gamma_p v_p(t)=\widehat g_i(e^{\tau t}\xi_i)\widehat g_j(e^{\tau t}\xi_j),
 \qquad \gamma_p\ge\rho .
\end{equation}
The right side of \eqref{freq} is the multiplier of $T_{e^{\tau t}}$ from \eqref{slice} on $\cos(\xi_i(x_i)+\xi_j(x_j)+\theta)$. Either frequency may be zero. Products on disjoint pairs have the product of the multipliers.

\begin{proposition}\label{test}
Suppose $P_0$ disjoint pairs of summands have total dimension at most $D/2$ and $R:=P_0\rho^2\to\infty$. Write $L:=\log R$ and let $I\subset[0,\log 2]$ be a closed interval of positive length independent of $n$. For every nonempty subcollection $\mathcal P$ of size $P$, suppose there is a family of real symmetric matrices $(S_{tu})_{t,u\in I}$ of order $O(L)$ with zero diagonal. The index set and the set of unordered pairs $\{a,b\}$ corresponding to nonzero entries are common to the entire family. For each such pair we have
\begin{equation}\label{corr}
 S_{tu}(a,b)=\frac{\lambda_{ab}}{P}\sum_{p\in\mathcal P}v_{p,ab}(t)v_{p,ab}(u),
 \qquad 0<\lambda_{ab}\lesssim1,\qquad |v_{p,ab}(t)|\sim1 ,
\end{equation}
where each $v_{p,ab}$ has the form \eqref{freq}. For a given $\mathcal P$, the frequencies and the factor $\gamma_p$ in \eqref{freq} may depend on $p$ and $\{a,b\}$. These data and $\lambda_{ab}$ are independent of $t,u$. The parameters $\tau,\rho,I$ are common to all subcollections. Suppose further that
\begin{equation}\label{gap}
 \|S_{tt}\|_{\op}\ge 1-C/R,\qquad \|S_{tu}\|_{\op}\le 1-c|t-u|^2
\end{equation}
with $c,C>0$ and all bounds uniform in the subcollection and the dimension. Then
\begin{equation}\label{pay}
C_{[1,2]}(X)\gtrsim R^{1/6}/L^{13/2} .
\end{equation}
\end{proposition}

We prove Proposition~\ref{test} in the next two subsections. For powers of order $K\sim R^{1/3}/L^2$, the first bound in \eqref{gap} ensures that an even power of $S_{tt}$ has trace bounded below. By the second bound in \eqref{gap}, the corresponding mixed trace decays exponentially in $K|t-u|^2$. We use the parameter $t$ in this comparison because the radii $e^{\tau t}$ may lie in an interval shrinking to a point.

\subsection{Cycle sums and second moments}
We realize the traces in the preceding comparison as sums over cycles. The first moment will distinguish two dilation parameters. To control the second moment, we must also count pairs of cycles that share vertices or edges. We use the parameters
\begin{equation}\label{size}
 N:=\lfloor R/L^6\rfloor,\quad K:=\lfloor N^{1/3}/2\rfloor,\quad
 \ell:=\lceil C_3L^3\rceil,\quad B_{tu}:=(1-1/K)S_{tu},
\end{equation}
where $C_3$ is a sufficiently large constant. We partition the $P_0$ pairs into $\ell$ groups of sizes differing by at most one. For each group $\mathcal P$, of size $P\sim P_0/L^3$, we construct a graph using its own matrices. The uniform estimates below allow us to choose $C_3$ at the end.

To each matrix index we associate a class of $N$ vertices. Independently for each label $p\in\mathcal P$, we choose a pair of classes $a<b$ corresponding to a nonzero entry with probability
\begin{equation*}
 \frac{8(1-1/K)\lambda_{ab}N}{P\rho^2}
\end{equation*}
and leave the label unused with the remaining probability. The sum of the displayed probabilities is $O(L^2N/(P\rho^2))=O(C_3/L)<1$ for large $R$. Conditional on the chosen classes, we select a vertex uniformly in each and join the two vertices by an edge labeled $p$. These vertex choices are independent. Parallel edges are allowed. Each label occurs at most once.

We equip the labels with independent uniform phases $\theta_p$ on $\TT:=\R/(2\pi\Z)$. On a realized edge $e$ with label $p$ and classes $a,b$ put
\begin{equation}\label{edge}
 w_e(t):=\tfrac12\rho\,v_{p,ab}(t)\cos\theta_p,\qquad
 P_{tu}(e):=\int w_e(t)w_e(u)\,\dd\theta_p
 =\tfrac18\rho^2v_{p,ab}(t)v_{p,ab}(u).
\end{equation}
In view of \eqref{freq} and \eqref{edge}, $|w_e|\le1/2$. By \eqref{corr}, each continuous function $v_{p,ab}$ is bounded away from zero on $I$ and thus has constant sign there. In particular $P_{tu}(e)\ge0$. For prescribed endpoints in two adjacent classes $a,b$, the sum of the weights over labels, including the assignment probabilities, is
\begin{equation}\label{ead}
 \sum_{p\in\mathcal P}\frac{8(1-1/K)\lambda_{ab}N}{P\rho^2}
 \cdot\frac1{N^2}\cdot\frac{\rho^2}8 v_{p,ab}(t)v_{p,ab}(u)=\frac{B_{tu}(a,b)}N.
\end{equation}
For distinct edges the joint sum runs over injective assignments of labels. We obtain an upper bound by dropping injectivity after expanding this sum. For $k\le K$ edges the injective sum is at least $1-O(k^2/P)$ times the product of the individual sums. To see this, we divide the summands in \eqref{ead} by their total for each edge. The resulting distribution on labels has largest atom $O(1/P)$ by \eqref{corr}. In $k$ independent choices any two agree with probability $O(1/P)$, so the probability of a collision is $O(k^2/P)$.

For each realization of the graph we average over independent signs $\varepsilon_x\in\{-1,1\}$ at its vertices to obtain
\begin{equation}\label{even}
 Z_t:=\operatorname{avg}_\varepsilon\prod_{e=xy}(1+\varepsilon_x\varepsilon_y w_e(t))
     =\sum_{F\ \mathrm{even}} w_F(t).
\end{equation}
Here $w_F(t)$ and $P_{tu}(F)$ denote the respective products over edges in $F$. Averaging over the signs annihilates each term with an odd degree at some vertex. Every factor on the left of \eqref{even} is positive. Each nonconstant monomial on the right has phase integral zero, since an edge label occurs only once. Thus $Z_t$ has phase integral one for every graph. We use $\mathbb E$ for expectation over the graph and $\int$ without a differential for integration over the joint probability space of graphs and phases.

A cycle is simple, unoriented, and has no distinguished starting point. Two distinct parallel edges form a cycle of length two. By summing over the cycles of length $k\ge2$ we obtain
\begin{equation}\label{cyc}
 \mathbb E\sum_{|C|=k}P_{tu}(C)\le\frac{\tr B_{tu}^k}{2k},
\end{equation}
with a reverse inequality up to a factor $1-O(k^2/N+k^2/P)$ for $3\le k\le K$. Indeed, a closed walk of length $k$ in the matrix indices has $N^k$ vertex assignments. At most a fraction $\binom{k}{2}/N$ have repeated vertices. For distinct vertices, the factors $1/N$ in \eqref{ead} cancel the factor $N^k$, and the restriction on the edge labels costs at most a fraction $O(k^2/P)$. Summation over the closed walks produces the trace in \eqref{cyc}. Each cycle has $2k$ descriptions with a specified initial vertex and orientation. For $k=2$ the four descriptions correspond to a choice of first vertex and first edge. Only the upper bound is needed in this case. Since $P\gtrsim N$ and $K^2/N\to0$, both errors tend to zero uniformly in the indicated range.

Different edge sets in \eqref{even} are orthogonal in the phases. Each even set decomposes into edge-disjoint cycles by successively removing cycles. Therefore
\begin{equation}\label{Ltwo}
 \int Z_t^2=\mathbb E\sum_{F\ \mathrm{even}}P_{tt}(F)
 \le\sum_{s\ge0}\frac1{s!}\left(\sum_{k\ge2}\frac{\tr B_{tt}^k}{2k}\right)^s
 \le e^{C_1L^2}.
\end{equation}
To justify the first inequality in \eqref{Ltwo}, we count all $s!$ orderings of a decomposition into $s$ edge-disjoint cycles. For each ordering we first sum over distinct labels on the union of the cycles. Once we drop distinctness, the bound in \eqref{cyc} applies separately to each cycle. For the last inequality we use $\tr B_{tt}^k\lesssim L(1-1/K)^k$ and $\sum_{k\ge1}(1-1/K)^k/k=\log K\le L$.

For $t\in I$ we consider the sum $Q_t:=\sum_C w_C(t)$ over all cycles of even length with $K/2\le |C|\le K$. For these cycles, integration in the phases alone yields
\begin{equation}\label{pair}
 \int Z_u w_C(t)\,\dd\theta=P_{tu}(C),\qquad
 \int Z_u w_C(t)w_{C'}(t)\,\dd\theta=P_{tu}(C\triangle C')P_{tt}(C\cap C').
\end{equation}
Odd cosine moments vanish, so in \eqref{even} only $F=C$ and $F=C\triangle C'$ contribute, respectively. Both sets are even. By \eqref{cyc} and \eqref{gap},
\begin{equation}\label{means}
 \int Z_t Q_t\gtrsim1,\qquad \int Z_u Q_t\lesssim L e^{-cK|t-u|^2/2}.
\end{equation}
Indeed, for every even $k$ in this range, $\tr B_{tt}^k\ge\|B_{tt}\|_{\op}^k\gtrsim1$ since $K/R\to0$, and the mixed trace is $O(Le^{-ck|t-u|^2})$.

We next prove $\int Z_u Q_t^2\lesssim L^2$ uniformly, including $u=t$. Identical cycles contribute $O(L)$ by \eqref{pair} and \eqref{cyc}. For vertex-disjoint pairs the unrestricted sums over labels factor, so the two trace bounds yield $O(L^2)$. It remains to estimate the contribution of distinct cycles with common vertices.

We specify an initial vertex and an orientation on the first cycle $C$, of length $k$, and cut the other cycle $C'$ at every vertex it shares with $C$. The edges of $C'\setminus C$ form $s\ge1$ paths with endpoints on $C$ and disjoint interiors outside $C$. A path may return to its starting point, and a path of length one may be parallel to an edge of $C$. In traversal order on $C'$ we list the ordered endpoints and the length of each path. This allows at most $(k^2K)^s$ lists. For any one list there are at most two choices of the edges of $C$ completing $C'$. Indeed, the symmetric difference of two choices is an even subset of $C$, hence either empty or all of $C$. The list and the shared edges determine the pair up to relabeling the new vertices, so no additional ordering factor occurs.

For each pattern we sum over labels on the union of the cycles. By \eqref{pair}, a shared edge carries $P_{tt}$ once and each other edge carries $P_{tu}$. All terms are nonnegative, so at this point we may drop the distinctness requirements on both the vertex and edge labels. For a new path of length $l$ with prescribed endpoints in classes $a,b$, the sum over its interior vertices and classes is bounded, by \eqref{ead} and \eqref{gap}, by
\begin{equation*}
 N^{l-1}\big[(B_{tu}/N)^l\big](a,b)
 =\frac{(B_{tu}^l)(a,b)}{N}\le\frac{\|B_{tu}\|_{\op}^l}{N}\le\frac1N.
\end{equation*}
Around $C$ the remaining sum is the trace of a product of $k$ matrices, each equal to $B_{tu}$ or $B_{tt}$. Its absolute value is $O(L)$ by \eqref{gap} and the bound on the matrix order. Dividing by the $2k$ descriptions of $C$, we bound the total contribution by
\begin{equation*}
 C_2L\sum_{K/2\le k\le K}\frac1k\sum_{s\ge1}\left(\frac{k^2K}{N}\right)^s\lesssim L ,
\end{equation*}
since $K^3/N\le1/8$ by \eqref{size}. This completes the bound for $\int Z_uQ_t^2$.

For $|t-u|\ge\sqrt{L/K}$ the mixed mean is $O(Le^{-cL/2})$, so \eqref{means} and the Cauchy--Schwarz inequality imply
\begin{equation*}
 1\lesssim\left|\int Q_t(Z_t-Z_u)\right|^2
 \le 2\int Q_t^2(Z_t+Z_u)\int(\sqrt{Z_t}-\sqrt{Z_u})^2 .
\end{equation*}
Since $\int Z_t=\int Z_u=1$, the last integral equals $2-2\int\sqrt{Z_tZ_u}$. Our second moment estimate thus implies
\begin{equation}\label{aff}
 \int\sqrt{Z_tZ_u}\le1-c_0/L^2\qquad (|t-u|\ge\sqrt{L/K})
\end{equation}
for some $c_0>0$ independent of the group. In the next step we use the multiplicativity of this integral under products.

\subsection{Many radii at one level}
We next combine the separation obtained for each group with the marginal bound \eqref{slice}. This will produce a single level at which many different ball averages contribute. We choose $M\sim\sqrt{K/L}$ points $t_i$ spaced $\sqrt{L/K}$ apart in $I$. On the product of the $\ell$ parameter spaces, $Y_i$ denotes the product of the functions $Z_{t_i}$ for the individual groups. By \eqref{Ltwo} and \eqref{aff}, for $C_3$ sufficiently large we have
\begin{equation}\label{orth}
 \sum_{j\ne i}\int\sqrt{Y_iY_j}\le M(1-c_0/L^2)^\ell\le1/8,\qquad
 \int Y_i^2\le \exp(C_4L^5).
\end{equation}
Indeed $\log M\le L$ and $\ell\ge C_3L^3$. The groups need not have identical matrices.

For a realized edge $e$ with label $p=(j_1,j_2)$ let $\xi_e(x_p):=\xi_{j_1}(x_{j_1})+\xi_{j_2}(x_{j_2})$, and let $\gamma_e$ be the corresponding factor in \eqref{freq}. Using independent vertex signs on the disjoint union of the graphs, we form the following average of Riesz products
\begin{equation}\label{riesz}
 F_\theta(x):=\operatorname{avg}_\varepsilon
 \prod_{e=vw}\left(1+\varepsilon_v\varepsilon_w\frac{\rho}{2\gamma_e}
           \cos(\xi_e(x_p)+\theta_p)\right).
\end{equation}
Each factor in \eqref{riesz} is positive since $\gamma_e\ge\rho$, and the phase integral of $F_\theta(x)$ is one for every $x$. To relate this function to $Y_i$, we take $r_i:=e^{\tau t_i}\in[1,2]$. For an edge joining classes $a,b$, the multiplier identity \eqref{freq} implies
\begin{equation*}
 \frac{\rho}{2\gamma_e}T_{r_i}\big[\cos(\xi_e(\,\cdot\,)+\theta_p)\big](0)
 =\tfrac12\rho\,v_{p,ab}(t_i)\cos\theta_p=w_e(t_i).
\end{equation*}
The edges involve disjoint pairs of summands, so the product average acts separately on these factors. Averaging the signs as in \eqref{even}, we conclude that $T_{r_i}F_\theta(0)=Y_i$. The total dimension of the pairs is at most $D/2$. Consequently \eqref{slice} and integration in the phases yield
\begin{equation*}
 W_i:=A_{r_i}F_\theta(0)\le2Y_i,\qquad \int W_i=1 .
\end{equation*}

For $W:=\max_i W_i$, the pointwise loss in replacing the sum by the maximum satisfies
\begin{equation*}
 \sum_iW_i-W\le\sum_{i<j}\min(W_i,W_j)\le2\sum_{i<j}\sqrt{Y_iY_j}.
\end{equation*}
Summing \eqref{orth} over $i$ and using $\int W_i=1$, we obtain
\begin{equation*}
 \int W\ge7M/8,\qquad \int W^2\le4\sum_i\int Y_i^2\le\exp(C_5L^5)=:H .
\end{equation*}
The layer integrals below $1$ and above $H$ contribute at most one each, the latter since $\int(W-H)_+\le H^{-1}\int W^2$. Consequently
\begin{equation}\label{layer}
 7M/8\le 2+(\log H)\sup_{\lambda>0}\lambda|\{W>\lambda\}| .
\end{equation}

In \eqref{layer}, $|\{W>\lambda\}|$ is the joint probability over all groups and their phases. To transfer this estimate to $X$, we use the translation identity $F_\theta(x+z)=F_{\theta+\xi(z)}(x)$ from \eqref{riesz}, where each used phase is incremented by $\xi_e(z_p)$ and unused phases are unchanged. Haar invariance therefore makes the distribution of $\max_i A_{r_i}F_\theta(x)$ independent of $x$.

In linear coordinates we choose $\mathcal Q_b:=[-b,b]^D$ containing $2B$. For $x\in\mathcal Q_a$ the averages at the radii $r_i$ are unchanged by restricting $F_\theta$ to $\mathcal Q_{a+b}$. Applying \eqref{weak} for radii in $[1,2]$ to this restriction and integrating in the parameters, we obtain
\begin{equation*}
|\mathcal Q_a|\lambda|\{W>\lambda\}|\le C_{[1,2]}(X)|\mathcal Q_{a+b}|.
\end{equation*}
Since $|\mathcal Q_{a+b}|/|\mathcal Q_a|\to1$ as $a\to\infty$, the supremum in \eqref{layer} is bounded by $C_{[1,2]}(X)$. With $M\sim\sqrt{K/L}$ and $K$ as in \eqref{size}, we obtain $C_{[1,2]}(X)\gtrsim M/L^5\sim R^{1/6}/L^{13/2}$, as asserted in \eqref{pay}. This completes the proof of Proposition~\ref{test}.

\section{Construction of the multiplier matrices}\label{mat}
We construct the matrices required in Proposition~\ref{test}. The graph of nonzero entries will consist of a path with leaves at each vertex. At equal parameters we construct an approximate eigenvector with eigenvalue one whose path coordinates decrease geometrically. At different parameters the ratios of the leaf and path coordinates force a strict loss in the operator norm. We first prove that both estimates persist under holomorphic perturbations and then apply them to the Fourier transforms of the block densities.

\subsection{Stability of the matrix construction}\label{stab}
We begin with a condition on Taylor coefficients that will allow us to choose the edge weights recursively. The reference functions $h,v_1,\ldots,v_d$ are holomorphic near zero and real on the real axis. Suppose $h$ has a zero of order $b\ge1$ at zero. With $\kappa:=4b$ we assume
\begin{equation}\label{jet}
 1-\sum_{\nu=1}^d c_\nu v_\nu(t)^4=c_*t^\kappa+O(t^{\kappa+1}),
 \qquad c_\nu,c_*>0,\qquad v_\nu(0)\ne0.
\end{equation}
We require in addition that $((v_\nu^4)^{(i)}(0))_{0\le i<\kappa,\,1\le\nu\le d}$ has rank $\kappa$.

We shall deduce \eqref{pay} from Proposition~\ref{test} whenever each of the $P_0$ disjoint pairs, of total dimension at most $D/2$, admits functions $h_p,v_{p,1},\ldots,v_{p,d}$ of the form \eqref{freq} sufficiently close to $h,v_1,\ldots,v_d$ on a small fixed complex disk. The allowed error, the disk and the interval $I$ depend only on the reference functions and the data in \eqref{jet}.

For each subcollection $\mathcal P$ write
\begin{equation}\label{cores}
 H(t,u):=\frac1P\sum_{p\in\mathcal P}h_p(t)h_p(u),\qquad
 V_\nu(t,u):=\frac1P\sum_{p\in\mathcal P}v_{p,\nu}(t)v_{p,\nu}(u).
\end{equation}
On the diagonal in \eqref{cores} we write $H(t):=H(t,t)$ and $V_\nu(t):=V_\nu(t,t)$. Beginning with $F_0:=1$, we solve successively, for $0\le j<J:=\lceil\log R\rceil$,
\begin{equation}\label{rec}
 F_j=\sum_\nu c_{j\nu} V_\nu^2+H^2G_j,\qquad
 F_{j+1}:=1-\zeta^2/G_j ,
\end{equation}
where $\zeta>0$ will be chosen independently of $J$. We vary only the coefficients corresponding to a single invertible minor of the derivative matrix. All remaining coefficients equal $c_\nu$ in \eqref{jet}.

To see why the recursion is uniform in $J$, let $\mathcal A$ be the real Banach space of functions continuous on a small closed disk centered at zero, holomorphic inside and real on its real diameter, with the supremum norm. Let $U$ be the set of column indices in the minor. The map
\begin{equation*}
 (a,G)\longmapsto\sum_{\nu\in U}a_\nu v_\nu^4+h^4 G
 \quad\text{from }\R^\kappa\times\mathcal A\text{ to }\mathcal A
\end{equation*}
is a bounded isomorphism. Indeed, the first $\kappa$ Taylor coefficients determine $a$ uniquely by the rank hypothesis and continuously by Cauchy's estimates. The remainder vanishes to order at least $\kappa=4b$, so division by $h^4$ defines $G$ holomorphically on the disk if the disk is small enough to exclude other zeros of $h$. The positive minimum of $|h|^4$ on the boundary and the maximum modulus principle control $\|G\|$. For the two complex analytic estimates, see Rudin~\cite[Theorems~10.24 and~10.26]{Rudin87}.

On replacing $v_\nu^4,h^4$ by $V_\nu^2,H^2$, the operator changes by an arbitrarily small amount in norm, uniformly in $\mathcal P$. The Neumann series for the inverse shows that the perturbed map is invertible and that its inverse depends continuously on the data. To solve \eqref{rec} we apply this inverse to $F_j-\sum_{\nu\notin U}c_\nu V_\nu^2$. At the reference functions and $F_j=1$ the coefficients are $c_{j\nu}=c_\nu$, and by \eqref{jet}
\begin{equation*}
 G_j(t)=\frac{1-\sum_\nu c_\nu v_\nu(t)^4}{h(t)^4}
 \longrightarrow \frac{c_*}{(h^{(b)}(0)/b!)^4}>0
 \qquad(t\to0).
\end{equation*}
We choose the disk small enough that the real part of this quotient is bounded below by a positive constant. By continuity, for some $\delta>0$ and all sufficiently small perturbations, $\|F_j-1\|\le\delta$ implies $c_{j\nu}\sim1$, $\|G_j\|\lesssim1$ and $\inf\Re G_j\gtrsim1$. We may therefore choose $\zeta>0$ independently of $j$ so that $\|F_{j+1}-1\|\le\zeta^2/\inf\Re G_j\le\delta$. Since $F_0=1$, induction proves the asserted uniformity.

We now attach $d$ leaves to each vertex of a path with vertices $0,\ldots,J-1$. With the correlations from \eqref{cores}, we assign weight $\zeta H(t,u)$ to each path edge and weight $\sqrt{c_{j\nu}}\,V_\nu(t,u)$ to the edge from $j$ to its $\nu$th leaf. These are the nonzero entries of a symmetric matrix $S_{tu}$. With $\zeta$ chosen as above, we take $I:=[a,2a]\subset(0,\log 2)$ inside the disk. Since $h(0)=0$ and the $G_j$ are uniformly bounded, taking $a$ sufficiently small and then the perturbations sufficiently small gives $|H(t)G_j(t)/\zeta|\le1/2$ on $I$ for every $j$. On this interval $|h_p|,|v_{p,\nu}|\sim1$ after reducing the allowed error, since $h$ does not vanish there. Thus \eqref{corr} holds.

We write $z:=(x,y)$, where $x_j$ and $y_{j\nu}$ are the path and leaf coordinates, respectively. On completing squares in \eqref{rec}, we obtain
\begin{align}
 \langle(I-S_{tt})z,z\rangle
 &=\sum_{j,\nu}\big|y_{j\nu}-\sqrt{c_{j\nu}}\,V_\nu(t)x_j\big|^2\notag\\
 &\quad+\sum_{j=0}^{J-2}\frac{\zeta^2}{G_j(t)}
   \left|x_{j+1}-\frac{H(t)G_j(t)}{\zeta}x_j\right|^2
   +H(t)^2G_{J-1}(t)|x_{J-1}|^2 .\label{sq}
\end{align}
Indeed, for $j\ge1$ the coefficient of $|x_j|^2$ is $F_j+\zeta^2/G_{j-1}=1$, and the first coefficient is $F_0=1$. With $x_0=1$, we choose the remaining coordinates to make both sums of squares vanish. Then $|x_j|\le2^{-j}$ and $|z|_2\ge1$. The last term is $O(4^{-J})=O(R^{-1})$, giving the first bound in \eqref{gap}.

For the mixed estimate we use the nonnegativity of the entries of $S_{tu}$. Replacing a unit vector by its coordinatewise absolute value can only increase the absolute value of the quadratic form. Thus the variational principle yields a nonnegative unit eigenvector $z=(x,y)$ with eigenvalue $\lambda:=\|S_{tu}\|_{\op}$. By \eqref{sq} and the entrywise inequality $S_{tu}\le(S_{tt}+S_{uu})/2$, we have $\lambda\le1$. Any leaf entry also implies $\lambda\gtrsim1$. The eigenvector equations on the leaves therefore yield
\begin{equation*}
 \lambda y_{j\nu}=\sqrt{c_{j\nu}}V_\nu(t,u)x_j,\qquad
 y_{j\nu}\sim x_j,\qquad \sum_j x_j^2\sim1 ,
\end{equation*}
because the number of leaves per vertex is bounded. The rank hypothesis following \eqref{jet} implies $v_\nu'(0)\ne0$ for some $\nu$. For this index, Cauchy's estimate (see Rudin~\cite[Theorem~10.26]{Rudin87}) ensures $|v_{p,\nu}'|\gtrsim1$ on $I$ when $a$ and the perturbations are sufficiently small. Each entry of $(S_{tt}+S_{uu})/2-S_{tu}$ is nonnegative by \eqref{corr}. Keeping only the edges to the $\nu$th leaf at each vertex, we deduce from \eqref{sq} that
\begin{align*}
 1-\lambda&\ge\left\langle\left(\frac{S_{tt}+S_{uu}}2-S_{tu}\right)z,z\right\rangle\\
 &\ge\sum_j\sqrt{c_{j\nu}}\,x_jy_{j\nu}
 \frac1P\sum_{p\in\mathcal P}(v_{p,\nu}(t)-v_{p,\nu}(u))^2\gtrsim |t-u|^2 .
\end{align*}
This proves \eqref{gap}. The order of each matrix is $(d+1)J=O(\log R)$, as required in Proposition~\ref{test}.

\subsection{Fourier zeros and Euclidean rigidity}\label{scal}
We prove the lower bound \eqref{many} by verifying the hypotheses of Section~\ref{stab} locally in the space of norms and exponents. The key fact is that a real Fourier zero exists unless $q=2$ and the norm is Euclidean. This assertion is related to the characterization of Hilbert space embeddings by Schoenberg~\cite[Theorem~1, p.~527]{Schoenberg38}. We include a direct argument to exhibit the role of the parallelogram identity.

For a reference space $E$ of dimension $d_0$ and exponent $q$, we denote the corresponding density from \eqref{dens} by $g$.

Suppose $\widehat g\ge0$ on $E^*$. In linear coordinates, for $x,y\in E$ and $\delta>0$ we then have
\begin{equation*}
  (2\pi)^{-d_0}\int_{E^*}(1-\cos(\xi\cdot x))(1-\cos(\xi\cdot y))\widehat g(\xi)e^{-\delta|\xi|_2^2}\,\dd\xi\ge0.
\end{equation*}
By Fubini's theorem and the one-dimensional Gaussian transform applied in each coordinate (see Stein and Shakarchi~\cite[Chapter~5, Theorem~1.4]{SS03}), the left side is a linear combination of values of $g$ convolved with $(4\pi\delta)^{-d_0/2}e^{-|\cdot|_2^2/(4\delta)}$. Since $g$ is bounded and continuous, passage to the limit $\delta\downarrow0$ yields
\begin{equation*}
  g(0)-g(x)-g(y)+\tfrac12(g(x+y)+g(x-y))\ge0.
\end{equation*}
On replacing $x,y$ by $tx,ty$ and using $g(tx)/g(0)=1-t^q\|x\|_E^q+O_x(t^{2q})$ as $t\downarrow0$, we obtain
\begin{equation*}
  \|x+y\|_E^q+\|x-y\|_E^q\le 2\|x\|_E^q+2\|y\|_E^q .
\end{equation*}
If $q>2$, the choice $x=y\ne0$ is impossible. If $q=2$, substitution of $x+y$ and $x-y$ yields the reverse inequality, hence the parallelogram identity. By the parallelogram criterion of Jordan and von Neumann~\cite[pp.~719--723]{JN35}, the norm is then induced by an inner product. Thus for $q>2$, or for $q=2$ and a norm on $E$ that does not come from an inner product, there is an $\omega$ with $\widehat g(\omega)<0$. The entire function $\varphi(\xi):=\widehat g(\xi\omega)$ has a positive real zero since $\varphi(0)=1$.

For a positive zero $\lambda_*$ of order $b$ we set $h(t):=\varphi(\lambda_* e^{\tau t})$ with $0<\tau\le1$ so small that $h$ has no other zero on $[-1,1]$. For the auxiliary functions we take
\begin{equation}\label{prod}
 v(t):=h(t)h(t-1),\qquad f(t):=v(t)^4.
\end{equation}
Recall that $\kappa=4b$. The function $f$ in \eqref{prod} is positive on $(0,1)$ and vanishes to order $\kappa$ at both ends. Hence $\int_0^1 f^{(i)}(t)\,\dd t=0$ for $1\le i\le\kappa$. These derivatives vanish to distinct orders at zero and are therefore linearly independent. Every nontrivial linear combination has mean zero and takes both signs.

For each unit vector in $\R^\kappa$ there is consequently a point $u\in(0,1)$ at which the corresponding combination is strictly negative. The same point works for an open neighborhood of that vector. A finite subcover provides points $u_\nu$ such that the convex hull of $(f'(u_\nu),\ldots,f^{(\kappa)}(u_\nu))$ contains zero in its interior, by separation.

For small $a>0$, $(0,\ldots,0,-a)$ is then a convex combination with all weights positive, since one can first reserve a sufficiently small weight for each point. We denote the weights by $p_\nu$ and set $A:=\sum_\nu p_\nu f(u_\nu)$. Then $v_\nu(t):=v(t+u_\nu)$ satisfies \eqref{jet} with $c_\nu:=p_\nu/A$ and $c_*:=a/(\kappa!A)$. The derivative rows of orders $1$ through $\kappa$ are independent, and a convex combination representing zero annihilates them but pairs positively with the value row. This gives the required rank.

For two copies of $E$, the frequency pairs in \eqref{freq} that realize $h$ and the translates $v_\nu$ of $v$ in \eqref{prod} are, respectively,
\begin{equation*}
 (\lambda_*\omega,0),\qquad
 (\lambda_*e^{\tau u_\nu}\omega,\lambda_*e^{\tau(u_\nu-1)}\omega),
 \qquad\gamma_p=\rho=1 .
\end{equation*}
We use the same frequencies for norms close to the reference norm in these coordinates and exponents close to $q$. The resulting functions converge uniformly on the disk to the reference functions. Indeed, the norms are uniformly equivalent, and the integrands on compact frequency sets are bounded by $C\exp(C|y|_2-c|y|_2^2)$. Dominated convergence therefore verifies the hypothesis of Section~\ref{stab} throughout a neighborhood of the reference pair $(E,q)$.

To make this construction uniform, we choose in each space a basis maximizing the absolute determinant among vectors of norm at most one. Replacing a basis vector by any unit vector shows that every coordinate of that vector has modulus at most one. Thus in dimension $d_0$ the resulting norms $p$ satisfy $|x|_\infty\le p(x)\le\sum_i|x_i|$. They form a relatively compact family on the Euclidean unit sphere, by a finite net argument using the common Lipschitz bound. The same inequalities hold in the closure, and the triangle inequality passes to the limit. Hence every limit is a norm. The distance $d(E)$ is continuous there since uniform convergence gives multiplicative comparison of norms with factors tending to one. We have $d(E)\le d_0$ by the two coordinate bounds. A sequence of nearly optimal maps normalized to have norm one has a convergent subsequence whose limit is bounded below by $1/d(E)$. The infimum is therefore attained, and $d(E)=1$ precisely for Euclidean norms.

For each $1\le d_0\le m$, the condition $(q-2)+(d(E)-1)\ge\delta$ defines a closed set of pairs of norms in this compact family and exponents $q\in[2,Q]$. A finite number of the preceding neighborhoods cover these sets. Of the $k$ indices in \eqref{many}, a proportion bounded below in terms of $m,Q,\delta$ therefore belongs to one neighborhood. For large $k$ we can select $P_0\sim k$ disjoint pairs from it, using at most $D/2$ dimensions in all, since each pair uses at most $2m$ dimensions and $D\ge k$.

By Proposition~\ref{test} with $R=P_0$ we obtain \eqref{many}. For bounded $k$, testing on indicators of expanding balls shows that $C_{[1,2]}(X)\ge1$. For repeated summands either all $\delta_j$ equal a positive constant or all vanish. In the first case we apply \eqref{many}, and in the second we let $p\to\infty$ in \eqref{stabU}. This proves the equivalence in Theorem~\ref{geom}. Finally, for $q\ge2+\delta$ we have $k=n$, so \eqref{many} also proves the lower bound in \eqref{full}.

\subsection{Multipliers approaching a Gaussian}\label{mov}
The compactness argument in Section~\ref{scal} requires a positive lower bound on the deviations in \eqref{dev}. To treat smaller deviations, we rescale the multipliers about different frequencies with the same dilation parameter. By the stability argument in Section~\ref{stab}, only the limiting function needs an exact zero.

For $0<\alpha<1/2$ and $\eta=n^{-\alpha}$ as in Theorem~\ref{trans}, we take $r:=2\sqrt{\log(1/\eta)}$ and $\tau:=r^{-2}$. We claim that two estimates on a positive proportion of the summands suffice for the lower bound in \eqref{crit}. In each such summand we require a functional $\omega_j\in E_j^*$ for which $\varphi_j(\xi):=\widehat g_j(\xi\omega_j)$ satisfies
\begin{equation}\label{near}
 \varphi_j(\xi)=e^{-\xi^2/4}+O(\eta)\quad(|\Im\xi|\le1).
\end{equation}
We also require a frequency $\lambda=\lambda_j>0$ with $\rho_j:=e^{-\lambda^2/4}$ such that
\begin{equation}\label{zoom}
 \eta r^{-m-2}\lesssim\rho_j\lesssim\eta,\qquad
 \rho_j^{-1}\varphi_j(\lambda e^{\tau z})\longrightarrow e^{-z/2}-1
\end{equation}
locally uniformly in complex $z$, with all estimates and convergence uniform over the chosen indices. In particular $\lambda^2=r^2+O(\log r)$.

We select $P_0\sim n$ disjoint pairs of total dimension at most $D/2$. In each pair we use a nonzero frequency on one eligible summand and frequency zero on the other. With $\rho:=c\eta r^{-m-2}$ for sufficiently small $c>0$ and $\gamma_p:=\rho_j$, \eqref{zoom} provides functions $h_p$ in \eqref{freq} approaching $h(t):=e^{-t/2}-1$. The zero at the origin is simple, so $\kappa=4$ in \eqref{jet}. Writing $x:=e^{-t/2}$ we also have
\begin{equation}\label{four}
 \rho_j^{-1/8}\varphi_j(\lambda e^{\tau t}/\sqrt8)\longrightarrow x^{1/8},
 \qquad \rho_j^{-1}\varphi_j(\lambda e^{\tau(t+2\log a)})\longrightarrow x/a-1
 \quad(a>0).
\end{equation}
For the first limit in \eqref{four}, the Gaussian term divided by $\rho_j^{1/8}$ equals $\exp(-\lambda^2(e^{2\tau t}-1)/32)$, which tends to $e^{-t/16}$ since $\lambda^2\tau\to1$. The error in \eqref{near} is $O(\eta/\rho_j^{1/8})=O(\eta^{1/2})$ after division, by \eqref{zoom}. The second limit follows by translation in \eqref{zoom}. Both limits hold locally uniformly, and both divisors are at least $\rho$.

Multiplying two translates as in \eqref{prod} would cost two small factors. To use only one small factor per edge, we combine the first limit function in \eqref{four} with the three translates for $a=1+y_i$, where $y:=(1/2,1,10)$. To verify \eqref{jet} for these four functions, we set $(\pi_1,\pi_2,\pi_3):=(120,38,13)/171$ and
\begin{equation}\label{quart}
 \mathcal W(x):=64\sqrt x+\sum_{i=1}^3(\pi_i/y_i)(x-1-y_i)^4 .
\end{equation}
Since $\sum \pi_i=1$, $\sum \pi_i y_i=4/3$ and $\sum \pi_i y_i^2=8$, we have
\begin{equation*}
 \mathcal W'(1)=\mathcal W''(1)=\mathcal W'''(1)=0,\qquad \mathcal W^{(4)}(1)=-60+24\sum_i \pi_i/y_i<0 .
\end{equation*}
With $x=e^{-t/2}$, the quotient $\mathcal W(x)/\mathcal W(1)$ in \eqref{quart} is a positive linear combination of the fourth powers of the limits in \eqref{four} and has the expansion \eqref{jet}. The derivative columns of the three quartics in orders one through three are $(-4y_i^3,12y_i^2,-24y_i)^{\mathsf T}$ and are independent by the Vandermonde determinant. The positive combination annihilates these three rows and has nonzero value, giving rank four. The change to $t$ preserves rank and the sign of the fourth derivative since $x'(0)\ne0$. The hypotheses of Section~\ref{stab} therefore hold for large $n$. Since $R=P_0\rho^2\sim n^{1-2\alpha}/(\log n)^{m+2}$ and $\log R\sim\log n$, we conclude from \eqref{pay} that
\begin{equation*}
 C_{[1,2]}(X)\gtrsim \frac{n^{(1-2\alpha)/6}}{(\log n)^{13/2+(m+2)/6}}
 =\frac{n^{(1-2\alpha)/6}}{(\log n)^{7+(m-1)/6}} .
\end{equation*}
Thus the lower bound in \eqref{crit} will follow once we verify \eqref{near} and \eqref{zoom} uniformly over the summands.

\section{The critical exponent for perturbations of Euclidean norms}\label{limit}
It remains to prove the lower bound in \eqref{crit} for $0<\alpha<1/2$. We verify \eqref{near} and \eqref{zoom} uniformly over the summands. Varying the exponent produces a radial term whose Fourier transform has a positive leading coefficient. A change of norm also contributes an angular term, which can change sign. We estimate the positive part of the sum of these terms on a sphere and then choose a direction along which the estimate persists in a complex neighborhood.

\subsection{Balancing the radial term against the Gaussian}
To locate the frequency in \eqref{zoom}, we expand the multiplier about its Gaussian value. Recall that $\eta=n^{-\alpha}$ with $0<\alpha<1/2$. We treat both cases of Theorem~\ref{trans} together by writing $q=2+\beta\eta$. In the first case $\beta=1$. Under \eqref{var} we have $\beta=\epsilon/\eta\in[0,1]$ and $s=(1-\beta)\eta$. In a summand of dimension $d\le m$, we choose coordinates in which the squared norm takes the form
\begin{equation*}
 \|y\|^2=|y|_2^2+\eta V(y),\qquad |V(y)|\lesssim |y|_2^2 ,
\end{equation*}
by the distance assumption or \eqref{var}. Here $V$ is even and homogeneous of degree two. In the first case $V$ need not converge. In the second we use the coordinates of \eqref{var}, so $V=(1-\beta)P+o(1-\beta)$ uniformly on the sphere when $s>0$, and $V=0$ when $s=0$.

For a function $U$ of polynomial growth we write
\begin{equation}\label{ft}
 \mathcal F_U(\xi):=\pi^{-d/2}\int_{\R^d}e^{-|y|_2^2-i\xi\cdot y}U(y)\,\dd y,\qquad
 F:=\mathcal F_V,\qquad G:=\mathcal F_{|\cdot|_2^2\log|\cdot|_2}.
\end{equation}
For $\omega_j(y):=\theta\cdot y$ with $|\theta|_2=1$ and $|\Im\xi|\le1$, we have
\begin{equation}\label{exp}
 \varphi_j(\xi)=(1+O(\eta))e^{-\xi^2/4}-\eta\big(F(\xi\theta)+\beta G(\xi\theta)\big)+O(\eta^2).
\end{equation}
To verify the expansion, we keep $V$ unchanged and expand $\exp(-(|y|_2^2+uV(y))^{1+v/2})$ in $(u,v)$ at zero with increment $(\eta,\beta\eta)$. The two partial derivatives at zero are $-V(y)e^{-|y|_2^2}$ and $-|y|_2^2\log|y|_2\,e^{-|y|_2^2}$. The second derivatives on this segment are bounded by $C(1+|y|_2^8)e^{-c|y|_2^2}$, integrable with weight $e^{|y|_2}$. The normalizing factor changes by a relative $O(\eta)$. This proves \eqref{exp} and \eqref{near}.

Recall from Section~\ref{mov} that $r=2\sqrt{\log(1/\eta)}$. Uniformly for $|\xi-r|\le r^{-3/4}$, we claim that
\begin{equation}\label{tail}
 G(\xi\theta)=(b_d+O(r^{-1/4}))r^{-d-2},\qquad b_d:=2^{d+1}\Gamma(1+d/2)>0 .
\end{equation}
The proof rests on the identity, valid for $u>0$,
\begin{equation*}
 u\log u=u+\int_0^\infty(e^{-tu}-1+tu e^{-t})\,\frac{\dd t}{t^2}.
\end{equation*}
The integral has derivative $\int_1^u\int_0^\infty e^{-vt}\,\dd t\,\dd v=\log u$ and vanishes at zero. Its numerator is $O(t^2(u+u^2))$ for $t\le1$ and $O(1+u)$ otherwise. Thus with $u:=|y|_2^2$ we may use Fubini's theorem and the Gaussian transform to obtain, for $H(v):=v^{-d/2}e^{-\xi^2/(4v)}$,
\begin{equation*}
 2G(\xi\theta)=-H'(1)+\int_0^\infty
 \big(H(1+t)-H(1)-te^{-t}H'(1)\big)\,\frac{\dd t}{t^2}.
\end{equation*}
The integral over $t\le1$ is exponentially small in $r^2$ by Taylor's formula, as are the terms involving $H(1)$ and $H'(1)$ for $t\ge1$. With $v:=r^2/(1+t)$ the remaining integral becomes
\begin{equation*}
 r^{-d-2}\int_0^{r^2/2}v^{d/2}(1-v/r^2)^{-2} e^{-(\xi/r)^2v/4}\,\dd v .
\end{equation*}
The integrand differs from $v^{d/2}e^{-v/4}$ by $O(r^{-7/4}v^{1+d/2}e^{-v/8})$ since $(\xi/r)^2=1+O(r^{-7/4})$. The omitted tail is exponentially small, giving \eqref{tail}.

To see how the frequency is chosen, suppose that throughout $|\xi-r|\le r^{-3/4}$ we have
\begin{equation}\label{bal}
 \varphi_j(\xi)=e^{-\xi^2/4}-(1+O(r^{-1/4}))T,\qquad
 \eta r^{-d-2}\lesssim T\lesssim\eta ,
\end{equation}
where $T$ is independent of $\xi$. We choose $\lambda:=2\sqrt{\log(1/T)}$. Then $\rho_j=T$ and $\lambda^2=r^2+O(\log r)$. For bounded complex $z$, $\lambda e^{z/r^2}$ lies in the disk since its distance to $r$ is $O((\log r)/r)$. Thus
\begin{equation*}
 \frac{\varphi_j(\lambda e^{z/r^2})}{\rho_j}
 =\exp\!\left(-\frac{\lambda^2}4(e^{2z/r^2}-1)\right)-1+O(r^{-1/4})
 =e^{-z/2}-1+O(r^{-1/4}) .
\end{equation*}
This proves \eqref{zoom} once we establish \eqref{bal}.

For an exactly Euclidean summand and $\beta=1$ we may take $V=0$. Then \eqref{exp} and \eqref{tail} yield \eqref{bal} with $T=\eta b_d r^{-d-2}$ since $\eta|e^{-\xi^2/4}|+\eta^2\lesssim\eta^{3/2}$ on the disk. Every one-dimensional summand is Euclidean after a linear change of coordinates, so it remains to consider $d\ge2$.

\subsection{The positive part of the first variation}
For $d\ge2$ the angular term $F$ in \eqref{exp} need not be small compared with the radial term $\beta G$. We first estimate the positive part of their sum at radius $r$. With $b_d$ as in \eqref{tail}, we set
\begin{equation}\label{mean}
 M_0(r):=\int |F(r\theta)|\,\dd\sigma(\theta),\qquad
 U_r(\theta):=F(r\theta)+\beta b_d r^{-d-2}.
\end{equation}
We claim that in both settings
\begin{equation}\label{mass}
 \int (U_r)_+\,\dd\sigma\gtrsim M_0(r)+r^{-d-2}.
\end{equation}
Averaging $F$ over directions replaces $V(y)$ by $|y|_2^2\int V(\omega)\,\dd\sigma(\omega)$ in \eqref{ft}. Applying $-\Delta$ to the Fourier transform of the Gaussian, we obtain
\begin{equation*}
 \int F(r\theta)\,\dd\sigma(\theta)
 =\left(\frac d2-\frac{r^2}4\right)e^{-r^2/4}\int V(\omega)\,\dd\sigma(\omega).
\end{equation*}
By \eqref{mean}, $(U_r)_+\ge F(r\,\cdot\,)_+$ and $(U_r)_+\ge U_r$. The identity $2F_+=|F|+F$ implies
\begin{equation}\label{upos}
 \int (U_r)_+\,\dd\sigma\ge
 \max\left\{\tfrac12 M_0(r),\ \beta b_d r^{-d-2}\right\}-C(1+r^2)e^{-r^2/4}.
\end{equation}
For $\beta\ge1/2$ we deduce \eqref{mass} from \eqref{upos}, since the exponential error is $o(r^{-d-2})$. In particular, when $\beta=1$ the distance hypothesis in Theorem~\ref{trans} suffices without any assumption on the first variation.

For $\beta<1/2$ we are in \eqref{var}, with $d=m\ge2$. It remains to show that $M_0(r)\gtrsim r^{-d-2}$. We choose the least nonnegative integer $\ell$ for which
\begin{equation}\label{mom}
 B_\ell(u):=\int (u\cdot\omega)^{2\ell}P(\omega)\,\dd\sigma(\omega),\qquad |u|_2=1,
\end{equation}
is not the restriction of a quadratic form. Such an $\ell$ exists and is at least two. Indeed, after division by their integrals these kernels form an approximate identity on even continuous functions. Outside two prescribed caps about $\pm u$ the kernel $(u\cdot\omega)^{2\ell}$ is bounded by $(1-b)^{2\ell}$ for some $b>0$, whereas on smaller caps it is at least $(1-b/2)^{2\ell}$. Thus the normalized moments converge uniformly to $P$, and the restrictions of quadratic forms form a closed finite-dimensional space.

For each unit vector $u$ we set $W_u(y):=|y|_2^{2-2\ell}(u\cdot y)^{2\ell}$ for $y\ne0$, with $W_u(0):=0$. Polar integration yields
\begin{equation}\label{comm}
 \int (u\cdot\theta)^{2\ell} F(r\theta)\,\dd\sigma(\theta)
 =\int V(\omega)\mathcal F_{W_u}(r\omega)\,\dd\sigma(\omega).
\end{equation}
Both sides have the same radial factor, since $V$ and $W_u$ have degree two. We compute the transform on the right using
\begin{equation*}
 |y|_2^{2-2\ell}e^{-|y|_2^2}
 =\frac{1}{\Gamma(\ell-1)}\int_1^\infty(t-1)^{\ell-2}e^{-t|y|_2^2}\,\dd t .
\end{equation*}
After multiplication by $(u\cdot y)^{2\ell}$ the integrand is absolutely integrable in $(y,t)$. We apply $(i u\cdot\nabla_\xi)^{2\ell}$ to $t^{-d/2}e^{-|\xi|_2^2/(4t)}$ at $\xi=r\omega$ and substitute $v:=r^2/t$. With $Q_\ell(x):=(-1)^\ell e^{x^2/4}(\dd/\dd x)^{2\ell}e^{-x^2/4}$, we obtain
\begin{align*}
 r^{d+2}\mathcal F_{W_u}(r\omega)
 &=\frac{1}{\Gamma(\ell-1)}\int_0^{r^2}
 v^{d/2}(1-v/r^2)^{\ell-2} Q_\ell(\sqrt v\,u\cdot\omega)e^{-v/4}\,\dd v\\
 &=\sum_{j=0}^\ell a_j(u\cdot\omega)^{2j}+O(r^{-2}),\qquad a_\ell\ne0 .
\end{align*}
The error from replacing the binomial factor by one and extending the integral to infinity is $O(r^{-2})$ uniformly in $u,\omega$. Since $Q_\ell$ has leading coefficient $(-1)^\ell2^{-2\ell}$, the coefficient of $(u\cdot\omega)^{2\ell}$ is
\begin{equation*}
 a_\ell=\frac{(-1)^\ell2^{-2\ell}}{\Gamma(\ell-1)}\int_0^\infty v^{d/2+\ell}e^{-v/4}\,\dd v
 =\frac{(-1)^\ell2^{d+2}\Gamma(d/2+\ell+1)}{\Gamma(\ell-1)}\ne0 .
\end{equation*}
By the choice of $\ell$ in \eqref{mom}, all $B_j$ with $j<\ell$ are restrictions of quadratic forms. Hence $\sum_{j=0}^\ell a_j B_j$ is not quadratic and is nonzero at some $u$. Inserting the expansion into \eqref{comm} and using $V=(1-\beta)(P+o(1))$ on the sphere, we find that the right side at this $u$ has modulus $\gtrsim r^{-d-2}$, since $1-\beta>1/2$. The left side is bounded by $M_0(r)$, which establishes \eqref{mass} in the remaining case.

\subsection{Choosing a direction on a short radial interval}
To pass from \eqref{mass} on a single sphere to \eqref{bal} on a complex disk, we estimate the variation of $F$ along each ray. We shall prove
\begin{equation}\label{rad}
 \int\sup_{|z|\le r^{-3/4}}|F((r+z)\theta)-F(r\theta)|\,\dd\sigma(\theta)\lesssim r^{-1/4}(M_0(r)+r^{-d-2}) .
\end{equation}
Uniform control of $F$ alone would lose the small factor $M_0(r)$. We use homogeneity to control displacement in the radial direction by derivatives of order two. Substituting $y\mapsto y/t$ in $F(t\xi)$ and differentiating at $t=1$, we obtain
\begin{equation}\label{hom}
 \xi\cdot\nabla F(\xi)=-(d+2)F(\xi)-2\Delta F(\xi).
\end{equation}
This holds for complex $\xi$ and uses no derivative of $V$. Put
\begin{equation}\label{neigh}
 N(a):=\int\sup_{|z|\le a}|F((r+z)\theta)|\,\dd\sigma(\theta),\qquad 0\le a\le1.
\end{equation}
By \eqref{mean} and \eqref{neigh}, $N(0)=M_0(r)$. Also $N(1)\lesssim1$ by \eqref{ft}. We take $s_0:=2d+6$ and $\delta:=1/(2s_0)$. For $0\le a\le1-\delta$ we claim
\begin{equation}\label{recM}
 N(a)\le M_0(r)+Cr^{-1/2}N(a+\delta)+Cr^{-d-4}.
\end{equation}

To estimate $\partial_i^2 F$ in \eqref{hom}, we take $h:=r^{-1/4}$, $p:=4d+14$ and $g(t):=F((r+z)(\theta+t e_i/r))$ for $0\le t\le1$, where $e_i$ is a coordinate vector. All its derivatives of fixed order are bounded uniformly for $|z|\le a$ by Gaussian decay. We interpolate the Taylor polynomial of degree $p-1$ at $0,h,\ldots,(p-1)h$ and differentiate twice at zero. Each coefficient is $O_p(h^{-2})$ by scaling and the remainders at the nodes are $O_p(h^p)$. Thus
\begin{equation*}
 |1+z/r|^2\,|\partial_i^2F((r+z)\theta)|=|g''(0)|
 \lesssim h^{-2}\sum_{j=0}^{p-1}|g(jh)|+h^{p-2}.
\end{equation*}
At a node $t=jh$ we put $u:=\theta+t e_i/r$. For large $r$ we have $\bigl|\,|u|_2(r+z)-r\bigr|\le a+2t\le a+\delta$. The map $\theta\mapsto u/|u|_2$ is bijective since the translated ball contains the origin in its interior. Radial projection has surface Jacobian $(1+t\theta_i/r)/|u|_2^d\sim1$, obtained by projecting a tangent frame onto the plane perpendicular to $u$ and scaling by $|u|_2^{-1}$. Hence the integral in $\theta$ of $\sup_{|z|\le a}|g(jh)|$ is $O(N(a+\delta))$.

Summing over $i$ and dividing \eqref{hom} by $r+z$, we obtain
\begin{equation}\label{dr}
 \int\sup_{|z|\le a}\left|\frac{\dd}{\dd z}F((r+z)\theta)\right|\dd\sigma(\theta)
 \lesssim r^{-1/2}N(a+\delta)+r^{-d-4}.
\end{equation}
Integrating the radial derivative along the segment from zero to $z$ and using \eqref{dr}, we obtain \eqref{recM}. After $s_0$ iterations starting at $a=1/2$, the term involving $N(1)$ is bounded by $C r^{-s_0/2}N(1)\lesssim r^{-d-3}$. Summing the intervening geometric series, we find $N(1/2)\lesssim M_0(r)+r^{-d-3}$. By Cauchy's estimate on the disk of radius $1/2$ (see Rudin~\cite[Theorem~10.26]{Rudin87}), the left side of \eqref{rad} is bounded by $Cr^{-3/4}N(1/2)$. This proves \eqref{rad} without differentiating the angular part of the norm.

We can now choose a single direction for which both estimates hold. By \eqref{mass} and \eqref{rad}, for a sufficiently small constant $\varepsilon>0$ the spherical average of
\begin{equation*}
 (U_r(\theta))_+-\varepsilon r^{1/4}
 \sup_{|z|\le r^{-3/4}}|F((r+z)\theta)-F(r\theta)|
\end{equation*}
is bounded below by $c(M_0(r)+r^{-d-2})$ for some $c>0$. At a direction $\theta_r$ where the integrand is at least its average, both of the following inequalities hold.
\begin{equation}\label{good}
 U_r(\theta_r)\gtrsim r^{-d-2},\qquad
 \sup_{|z|\le r^{-3/4}}|F((r+z)\theta_r)-F(r\theta_r)|
 \lesssim r^{-1/4}U_r(\theta_r).
\end{equation}
For $\theta=\theta_r$, we substitute \eqref{tail} and \eqref{good} into \eqref{exp}. The choice $T:=\eta U_r(\theta_r)$ satisfies $\eta r^{-d-2}\lesssim T\lesssim\eta$ since $F$ is bounded on real frequencies. The error in the angular term is $O(r^{-1/4}T)$, and the same bound holds for the error in the radial term by \eqref{tail}. On the disk $|\xi-r|\le r^{-3/4}$ we also have $\eta|e^{-\xi^2/4}|+\eta^2\lesssim\eta^{3/2}=o(r^{-1/4}T)$. This proves \eqref{bal}.

All estimates are uniform in the summand. In particular, \eqref{zoom} holds with the same dilation parameter $\tau=r^{-2}$ for every summand. The argument in Section~\ref{mov} now proves the lower bound in \eqref{crit} in both cases of Theorem~\ref{trans}. Together with the upper bounds of Section~\ref{ang}, this completes the proof.

\section*{Acknowledgements}
\phantomsection\addcontentsline{toc}{section}{Acknowledgements}
\noindent S.-C. Mao is supported by the China Postdoctoral Science Foundation (Grant No.~2026M793367). Y.~Zhang is supported by the European Research Council under the European Union's Horizon 2020 research and innovation programme (grant agreement No.~945655, GEOSUB).

\medskip
\noindent\textbf{AI declaration.}
The authors used OpenAI's ChatGPT to explore proof strategies, develop and check mathematical arguments, and revise the manuscript.

\phantomsection

\medskip
\noindent\begin{minipage}[t]{.6\linewidth}
\raggedright
Sheng-Chen Mao (\textit{corresponding author})\\
School of Mathematics and Statistics\\
Lanzhou University, No. 222 Tianshui South Road\\
Lanzhou 730000, P.R. China\\
\texttt{maoshengchen@lzu.edu.cn}\\
\texttt{maosci@163.com}
\end{minipage}\hfill
\begin{minipage}[t]{.42\linewidth}
\raggedright
Ye Zhang\\
SISSA\\
Via Bonomea, 265\\
34136 Trieste, Italy\\
\texttt{yezhang@sissa.it}\\
\texttt{zhangye0217@gmail.com}
\end{minipage}
\end{document}